\documentclass{amsart}
\usepackage{setspace}
\usepackage{a4}
\usepackage{amsthm}
\usepackage{latexsym}
\usepackage{amsfonts}
\usepackage{graphicx}
\usepackage{textcomp}
\usepackage{cite}
\usepackage{enumerate}
\usepackage{amssymb}
\usepackage{hyperref}
\usepackage{amsmath}
\usepackage{tikz}
\usepackage[mathscr]{euscript}
\usepackage{mathtools}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{definition}[theorem]{Definition}

\newtheorem{problem}[theorem]{Problem}

\title{This is the title}
\usepackage{fancyhdr}

\begin{document}
\hrule\hrule\hrule\hrule\hrule
\vspace{0.3cm}	
\begin{center}
{\bf{Non-Archimedean John, Non-Archimedean Dvoretzky-Milman, Non-Archimedean Type-Cotype and Non-Archimedean Kwapien Problems}}\\
\vspace{0.3cm}
\hrule\hrule\hrule\hrule\hrule
\vspace{0.3cm}
\textbf{K. MAHESH KRISHNA}\\
School of Mathematics and Natural Sciences\\
Chanakya University Global Campus\\
NH-648, Haraluru Village\\
Devanahalli Taluk, 	Bengaluru  North District\\
Karnataka State, 562 110, India\\
Email: kmaheshak@gmail.com \\

Date: \today
\end{center}

\hrule\hrule
\vspace{0.5cm}
\textbf{Abstract}: We ask for non-Archimedean version of following four: (1) John Theorem, (2) Dvoretzky-Milman Theorem, (3) Type-Cotype of Banach space, (4) Kwapien Theorem.

\textbf{Keywords}: John Theorem, Dvoretzky Theorem, Type-Cotype of Banach space, Kwapien Theorem.

\textbf{Mathematics Subject Classification (2020)}: 47B10, 47L20, 12J25, 46S10.

\hrule

\hrule

 \section{Non-Archimedean  John and Dvoretzky-Milman  Problems}
  Let $\mathcal{X}$ and $\mathcal{Y}$ be two finite dimensional Banach spaces having same dimension. The \textbf{Banach-Mazur distance} between $\mathcal{X}$ and $\mathcal{Y}$ is defined as 
  \begin{align*}
  	d_{BM}(\mathcal{X}, \mathcal{Y})\coloneqq \inf\{\|T\|\|T^{-1}\|: T: \mathcal{X} \to \mathcal{Y} \text{ is invertible linear operator}\}.
  \end{align*}
  For $n \in \mathbb{N}$, let $(\mathbb{R}^n, \langle \cdot, \cdot \rangle)$ be the standard Euclidean space. Famous John's theorem says following. 
  \begin{theorem}\cite{JOHN, ALBIACKALTON} \textbf{(John Theorem)}
  	 If $\mathcal{X}$ is any $n$-dimensional real Banach space, then 
  	 \begin{align*}
	d_{BM}(\mathcal{X}, (\mathbb{R}^n, \langle \cdot, \cdot \rangle))\leq \sqrt{n}.
  	 \end{align*}
  \end{theorem}
  Following  surprising result says that every finite dimensional Banach space has a subspace which is close (in the Banach-Mazur distance) to Euclidean space \cite{DVORETZKY}.
   \begin{theorem}\cite{DVORETZKY, MILMAN, ALBIACKALTON} \textbf{(Dvoretzky-Milman Theorem)}
  	There is a universal number $C>0$ satisfying the following property: If $\mathcal{X}$ is any $n$-dimensional real Banach space and $0<\varepsilon < \frac{1}{3}$, then for every natural number 	
  		\begin{align*}
  			k\leq C \frac{\varepsilon^2}{|\log \varepsilon|}\log n,
  		\end{align*}
  		there exists  a $k$-dimensional  subspace $\mathcal{Y}$ of $\mathcal{X}$ such that 
  		\begin{align*}
  			d_{BM}(\mathcal{Y}, (\mathbb{R}^k, \langle \cdot, \cdot \rangle))<1+\varepsilon.
  	\end{align*}
  \end{theorem}
 We refer  \cite{MILMANSCHECHTMAN, MILMANBOOK, MILMAN, MILMAN1992, FIGIEL2, SZANKOWSKI, MATOUSEK, MATSAKPLICHKO, PISIERBOOK, GORDONGUEDONMEYER, FIGIEL, FIGIEL3, FIGIELLINDENSTRAUSSMILMAN, SCHECHTMAN, GORDON2, PISIERBOOK2, MILMANSCHECHTMAN, FIGIELLINDENSTRAUSSMILMAN, GORDON3} for more information on Dvoretzky-Milman theorem.

Let $\mathbb{K}$ be a field. A map $|\cdot|: \mathbb{K} \to [0, \infty)$ is said to be a \textbf{non-Archimedean  valuation}  if following conditions are satisfied.
\begin{enumerate}[\upshape(i)]
	\item If $\lambda  \in \mathbb{K}$ is such that $|\lambda|=0$, then $\lambda=0$.
	\item $|\lambda \mu|=|\lambda||\mu|$ for all $\lambda, \mu  \in \mathbb{K}$.
	\item (Ultra-triangle inequality) $|\lambda+\mu|\leq \max\{|\lambda|, |\mu|\}$ for all $\lambda, \mu \in \mathbb{K}$.
\end{enumerate}
In this case, $\mathbb{K}$ is called as a \textbf{non-Archimedean valued field} \cite{SCHIKHOF}. If $\mathbb{K}$ is complete  in the ultra-metric 
\begin{align*}
	d(\lambda, \mu)\coloneqq |\lambda-\mu|, \quad \forall \lambda, \mu \in \mathbb{K}, 
\end{align*}
then $\mathbb{K}$ is called as a complete non-Archimedean valued field.  In the paper, we assume that $\mathbb{K}$ is complete. Let $\mathcal{X}$ be a vector space over a complete non-Archimedean valued field $\mathbb{K}$ with valuation $|\cdot|$. A map $\|\cdot\|: \mathcal{X} \to [0, \infty)$ is said to be a \textbf{non-Archimedean norm} if following conditions holds.
\begin{enumerate}[\upshape(i)]
	\item If $x \in \mathcal{X}$ is such that $\|x\|=0$, then $x=0$.
	\item $\|\lambda x\|=|\lambda|\|x\|$ for all $\lambda \in \mathbb{K}$, for all $x \in \mathcal{X}$.
	\item (Ultra-norm inequality) $\|x+y\|\leq \max\{\|x\|, \|y\|\}$ for all $x,y \in \mathcal{X}$.
\end{enumerate}
In this case, $\mathcal{X}$ is called as a \textbf{non-Archimedean linear space} (NALS) \cite{GARCIASCHIKHOF}. If $\mathcal{X}$ is complete  in the ultra-metric
\begin{align*}
	d(x, y)\coloneqq \|x-y\|, \quad \forall x, y \in \mathcal{X},
\end{align*}
then $\mathcal{X}$ is called as a non-Archimedean Banach space.  Let $\mathcal{X}$ and $\mathcal{Y}$ be finite dimensional non-Archimedean Banach spaces having same dimension. The \textbf{non-Archimedean Banach-Mazur distance} between $\mathcal{X}$ and $\mathcal{Y}$ is defined as 
\begin{align*}
	d_{BM}(\mathcal{X}, \mathcal{Y})\coloneqq \inf\{\|T\|\|T^{-1}\|: T: \mathcal{X} \to \mathcal{Y} \text{ is invertible linear operator}\}.
\end{align*}
Given $n \in \mathbb{N}$ and a complete non-Archimedean valued field $\mathbb{K}$,  the standard  vector space  $\mathbb{K}^n$ is a non-Archimedean Banach space equipped with norm 
\begin{align*}
	\|(\lambda_j)_{j=1}^n \|\coloneqq \max_{1\leq j \leq n}|\lambda_j|, \quad \forall (\lambda_j)_{j=1}^n \in \mathbb{K}^n.
\end{align*}

\begin{problem}
	\textbf{(Non-Archimedean John Problem)} 
		Let $\mathscr{K}$ be the set of all complete non-Archimedean valued fields. What is the best function $\Psi: \mathscr{K}  \times \mathbb{N} \to (0, \infty)$  satisfying the following property: If $\mathcal{X}$ is any $n$-dimensional non-Archimedean Banach space over $\mathbb{K}$, then 
	\begin{align*}
		d_{BM}(\mathcal{X}, (\mathbb{K}^n, \langle \cdot, \cdot \rangle))\leq \phi(\mathbb{K}, n).
	\end{align*}
\end{problem}

  \begin{problem}\label{MODULARDVORETZKYPROBLEM} \textbf{(Non-Archimedean Dvoretzky-Mliman Problem)}
  		Let $\mathscr{K}$ be the set of all complete non-Archimedean valued fields. What is the best function $\Psi: \mathscr{K} \times (0, \infty) \times \mathbb{N} \to (0, \infty)$  satisfying the following property: If $\mathcal{X}$ is any $n$-dimensional non-Archimedean Banach space over a complete non-Archimedean valued field $\mathbb{K}$ and $\varepsilon>0$, then for every natural number 	
  		\begin{align*}
  			k\leq \Psi(\mathbb{K}, \varepsilon, n),
  		\end{align*}
  		there exists  a $k$-dimensional complete subspace $\mathcal{Y}$ of $\mathcal{X}$ such that 
  		\begin{align*}
  			d_{BM}(\mathcal{Y}, (\mathbb{K}^k, \|\cdot\|))<1+\varepsilon.
  	\end{align*}
  \end{problem}

\section{Non-Archimedean  Type-Cotype  and  Kwapien  Problems}
  Let $\mathcal{H}$ be a Hilbert space and  $n\in \mathbb{N}$. Then  for  $h_1, \dots , h_n \in \mathcal{H}$, we have the generalized parallelogram identity 
  \begin{align}\label{H2}
  	\frac{1}{2^n}\sum_{\varepsilon_1, \dots,  \varepsilon_n \in \{-1, 1\}}	\left\|\sum_{j=1}^{n}\varepsilon_j h_j\right\|^2=\sum_{j=1}^{n}\|h_j\|^2.
  \end{align}
  On the other hand, celebrated Jordan-von Neumann result says that Equality (\ref{H2})  characterizes the Hilbert space \cite{JORDANVONNEUMANN}. 
  Equality (\ref{H2})  motivated the definition of Type and Cotype for Banach spaces. 
  \begin{definition}\cite{ALBIACKALTON}
  	Let $1\leq p \leq 2$. A Banach space $\mathcal{X}$ is said to be of \textbf{(Rademacher) Type $p$} if there exists $T_p(\mathcal{X})>0$ such that 
  	\begin{align*}
  		\left(\frac{1}{2^n}\sum_{\varepsilon_1, \dots,  \varepsilon_n \in \{-1, 1\}}	\left\|\sum_{j=1}^{n}\varepsilon_j x_j\right\|^p\right)^\frac{1}{p}	\leq T_p(\mathcal{X})\left(\sum_{j=1}^{n}\|x_j\|^p\right)^\frac{1}{p},  \quad \forall 	x_1, \dots , x_n \in \mathcal{X}, ~\forall n \in \mathbb{N}.
  	\end{align*}
  \end{definition}
  \begin{definition}\cite{ALBIACKALTON}
  	Let $2\leq q  <\infty$. A Banach space $\mathcal{X}$ is said to be of  \textbf{(Rademacher) Cotype $q$} if there exists $C_q(\mathcal{X})>0$ such that 
  	\begin{align*}
  		\left(\sum_{j=1}^{n}\|x_j\|^q\right)^\frac{1}{q}\leq C_q(\mathcal{X}) \left(\frac{1}{2^n}\sum_{\varepsilon_1, \dots,  \varepsilon_n \in \{-1, 1\}}	\left\|\sum_{j=1}^{n}\varepsilon_j x_j\right\|^q\right)^\frac{1}{q}, \quad \forall 	x_1, \dots , x_n \in \mathcal{X}, ~\forall n \in \mathbb{N}.
  	\end{align*}	
  \end{definition}
There is a vast literature on Type-Cotype of Banach spaces, see  \cite{LATALAOLESZKIEWICZ, SZAREK, HANDBOOK1, HANDBOOK2, ALBIACKALTON, LIQUEFFELEC1, LIQUEFFELEC2, DIESTELJARCHOWTONGE, MAUREY, PISIERBOOK3}.  In 1972, Kwapien proved the following breakthrough result using Type-Cotype notions \cite{KWAPIEN}.
\begin{theorem} \cite{KWAPIEN, YAMASAKI} \textbf{(Kwapien Theorem)} 
A Banach space $\mathcal{X}$ has Type 2 and Cotype 2 if and only if it is isomorphic to a Hilbert space. 
\end{theorem}
We ask for  non-Archimedean version of previous Type-Cotype and Kwapien theorem as follows. 
 Let $\mathbb{K}$ be a complete non-Archimedean valued field. Define
\begin{align*}
	c_0(\mathbb{N}, \mathbb{K})\coloneqq \{\{x_n\}_{n=1}^\infty:x_n \in \mathbb{K}, \forall n \in \mathbb{N}, \lim_{n\to \infty}|x_n|=0\}.
\end{align*} 
Then $c_0(\mathbb{N}, \mathbb{K})$ is a non-Archimedean Banach  space w.r.t. the norm
\begin{align*}
	\|\{x_n\}_{n=1}^\infty\|\coloneqq \max_{n\in \mathbb{N}}|x_n|, \quad \forall \{x_n\}_{n=1}^\infty\in 	c_0(\mathbb{N}, \mathbb{K}).
\end{align*}
The space  $c_0(\mathbb{N}, \mathbb{K})$  is very important (among other non-Archimedean Banach  spaces) and is known as p-adic Hilbert space, see \cite{KALISCH, ANIELLOMANCINIPARISI, ANIELLOMANCINIPARISI2}.
  \begin{problem} 
  	\textbf{(Non-Archimedean Type-Cotype and Non-Archimedean Kwapien Problems)} Whether there is a way to define non-Archimedean Type  and non-Archimedean Cotype  for  non-Archimedean Banach spaces which will characterize the standard non-Archimedean Banach spaces $c_0(\mathbb{N}, \mathbb{K})$? i.e., whether we have a non-Archimedean Kwapien theorem? 
  \end{problem}

 \bibliographystyle{plain}

\begin{thebibliography}{10}
 	
 	\bibitem{ALBIACKALTON}
 	Fernando Albiac and Nigel~J. Kalton.
 	\newblock {\em Topics in {B}anach space theory}, volume 233 of {\em Graduate
 		Texts in Mathematics}.
 	\newblock Springer, 2016.
 	
 	\bibitem{ANIELLOMANCINIPARISI2}
 	Paolo Aniello, Stefano Mancini, and Vincenzo Parisi.
 	\newblock Trace class operators and states in {{\(p\)}}-adic quantum mechanics.
 	\newblock {\em J. Math. Phys.}, 64(5):45, 2023.
 	
 	\bibitem{ANIELLOMANCINIPARISI}
 	Paolo Aniello, Stefano Mancini, and Vincenzo Parisi.
 	\newblock Quantum mechanics on a {{\(p\)}}-adic {Hilbert} space: foundations
 	and prospects.
 	\newblock {\em Int. J. Geom. Methods Mod. Phys.}, 21(10):36, 2024.
 	
 	\bibitem{MILMANBOOK}
 	Shiri Artstein-Avidan, Apostolos Giannopoulos, and Vitali~D. Milman.
 	\newblock {\em Asymptotic geometric analysis. {I}}, volume 202 of {\em Math.
 		Surv. Monogr.}
 	\newblock Providence, RI: American Mathematical Society (AMS), 2015.
 	
 	\bibitem{DIESTELJARCHOWTONGE}
 	Joe Diestel, Hans Jarchow, and Andrew Tonge.
 	\newblock {\em Absolutely summing operators}, volume~43 of {\em Cambridge
 		Studies in Advanced Mathematics}.
 	\newblock Cambridge University Press, Cambridge, 1995.
 	
 	\bibitem{DVORETZKY}
 	Aryeh Dvoretzky.
 	\newblock Some results on convex bodies and {B}anach spaces.
 	\newblock In {\em Proc. {I}nternat. {S}ympos. {L}inear {S}paces ({J}erusalem,
 		1960)}, pages 123--160. Jerusalem Academic Press, Jerusalem; Pergamon,
 	Oxford, 1961.
 	
 	\bibitem{FIGIEL3}
 	T.~Figiel.
 	\newblock Some remarks on {D}voretzky's theorem on almost spherical sections of
 	convex bodies.
 	\newblock {\em Colloq. Math.}, 24:241--252, 1971/72.
 	
 	\bibitem{FIGIEL}
 	T.~Figiel.
 	\newblock A short proof of {D}voretzky's theorem.
 	\newblock In {\em S\'{e}minaire {M}aurey-{S}chwartz 1974--1975: {E}spaces
 		{$L^{p}$}, applications radonifiantes et g\'{e}om\'{e}trie des espaces de
 		{B}anach, {E}xp. {N}o. {XXIII}}. 1975.
 	
 	\bibitem{FIGIEL2}
 	T.~Figiel.
 	\newblock A short proof of {D}voretzky's theorem on almost spherical sections
 	of convex bodies.
 	\newblock {\em Compositio Math.}, 33(3):297--301, 1976.
 	
 	\bibitem{FIGIELLINDENSTRAUSSMILMAN}
 	T.~Figiel, J.~Lindenstrauss, and V.~D. Milman.
 	\newblock The dimension of almost spherical sections of convex bodies.
 	\newblock {\em Acta Math.}, 139(1-2):53--94, 1977.
 	
 	\bibitem{GORDONGUEDONMEYER}
 	Y.~Gordon, O.~Guedon, and M.~Meyer.
 	\newblock An isomorphic {D}voretzky's theorem for convex bodies.
 	\newblock {\em Studia Math.}, 127(2):191--200, 1998.
 	
 	\bibitem{GORDON3}
 	Yehoram Gordon.
 	\newblock Some inequalities for {Gaussian} processes and applications.
 	\newblock {\em Isr. J. Math.}, 50:265--289, 1985.
 	
 	\bibitem{GORDON2}
 	Yehoram Gordon.
 	\newblock Gaussian processes and almost spherical sections of convex bodies.
 	\newblock {\em Ann. Probab.}, 16(1):180--188, 1988.
 	
 	\bibitem{JOHN}
 	Fritz John.
 	\newblock Extremum problems with inequalities as subsidiary conditions.
 	\newblock Studies {Essays}, pres. to {R}. {Courant}, 187-204 (1948)., 1948.
 	
 	\bibitem{HANDBOOK1}
 	W.~B. Johnson and J.~Lindenstrauss, editors.
 	\newblock {\em Handbook of the geometry of {B}anach spaces. {V}ol. {I}}.
 	\newblock North-Holland Publishing Co., Amsterdam, 2001.
 	
 	\bibitem{HANDBOOK2}
 	W.~B. Johnson and J.~Lindenstrauss, editors.
 	\newblock {\em Handbook of the geometry of {B}anach spaces. {V}ol. 2}.
 	\newblock North-Holland, Amsterdam, 2003.
 	
 	\bibitem{JORDANVONNEUMANN}
 	P.~Jordan and J.~von Neumann.
 	\newblock On inner products in linear, metric spaces.
 	\newblock {\em Ann. Math. (2)}, 36:719--723, 1935.
 	
 	\bibitem{KALISCH}
 	G.~K. Kalisch.
 	\newblock On p-adic {Hilbert} spaces.
 	\newblock {\em Ann. Math. (2)}, 48:180--192, 1947.
 	
 	\bibitem{KWAPIEN}
 	S.~Kwapie{\'n}.
 	\newblock Isomorphic characterizations of inner product spaces by orthogonal
 	series with vector valued coefficients.
 	\newblock {\em Stud. Math.}, 44:583--595, 1972.
 	
 	\bibitem{LATALAOLESZKIEWICZ}
 	Rafal Latala and Krzysztof Oleszkiewicz.
 	\newblock On the best constant in the {K}hinchin-{K}ahane inequality.
 	\newblock {\em Studia Math.}, 109(1):101--104, 1994.
 	
 	\bibitem{LIQUEFFELEC1}
 	Daniel Li and Herve Queffelec.
 	\newblock {\em Introduction to {B}anach spaces: analysis and probability.
 		{V}ol. 1}, volume 166 of {\em Cambridge Studies in Advanced Mathematics}.
 	\newblock Cambridge University Press, Cambridge, 2018.
 	
 	\bibitem{LIQUEFFELEC2}
 	Daniel Li and Herve Queffelec.
 	\newblock {\em Introduction to {B}anach spaces: analysis and probability.
 		{V}ol. 2}, volume 167 of {\em Cambridge Studies in Advanced Mathematics}.
 	\newblock Cambridge University Press, Cambridge, 2018.
 	
 	\bibitem{MATOUSEK}
 	J.~Matousek.
 	\newblock {\em Lectures on discrete geometry}, volume 212 of {\em Graduate
 		Texts in Mathematics}.
 	\newblock Springer-Verlag, New York, 2002.
 	
 	\bibitem{MATSAKPLICHKO}
 	Ivan Matsak and Anatolij Plichko.
 	\newblock Dvoretzky's theorem by {G}aussian method.
 	\newblock In {\em Functional analysis and its applications}, volume 197 of {\em
 		North-Holland Math. Stud.}, pages 171--184. Elsevier Sci. B. V., Amsterdam,
 	2004.
 	
 	\bibitem{MAUREY}
 	Bernard Maurey.
 	\newblock Type, cotype and {{\(K\)}}-convexity.
 	\newblock In {\em Handbook of the geometry of Banach spaces. Volume 2}, pages
 	1299--1332. Amsterdam: North-Holland, 2003.
 	
 	\bibitem{MILMAN1992}
 	V.~Milman.
 	\newblock Dvoretzky's theorem---thirty years later.
 	\newblock {\em Geom. Funct. Anal.}, 2(4):455--479, 1992.
 	
 	\bibitem{MILMAN}
 	V.~D. Milman.
 	\newblock A new proof of {A}. {D}voretzky's theorem on cross-sections of convex
 	bodies.
 	\newblock {\em Funkcional. Anal. i Prilo\v{z}en.}, 5(4):28--37, 1971.
 	
 	\bibitem{MILMANSCHECHTMAN}
 	Vitali~D. Milman and Gideon Schechtman.
 	\newblock {\em Asymptotic theory of finite-dimensional normed spaces}, volume
 	1200 of {\em Lecture Notes in Mathematics}.
 	\newblock Springer-Verlag, Berlin, 1986.
 	
 	\bibitem{GARCIASCHIKHOF}
 	C.~Perez-Garcia and W.~H. Schikhof.
 	\newblock {\em Locally convex spaces over non-{Archimedean} valued fields},
 	volume 119 of {\em Camb. Stud. Adv. Math.}
 	\newblock Cambridge: Cambridge University Press, 2010.
 	
 	\bibitem{PISIERBOOK3}
 	Gilles Pisier.
 	\newblock {\em Factorization of linear operators and geometry of {Banach}
 		spaces}, volume~60 of {\em Reg. Conf. Ser. Math.}
 	\newblock Providence, RI: American Mathematical Society (AMS), 1986.
 	
 	\bibitem{PISIERBOOK2}
 	Gilles Pisier.
 	\newblock Probabilistic methods in the geometry of {B}anach spaces.
 	\newblock In {\em Probability and analysis ({V}arenna, 1985)}, volume 1206 of
 	{\em Lecture Notes in Math.}, pages 167--241. Springer, Berlin, 1986.
 	
 	\bibitem{PISIERBOOK}
 	Gilles Pisier.
 	\newblock {\em The volume of convex bodies and {B}anach space geometry},
 	volume~94 of {\em Cambridge Tracts in Mathematics}.
 	\newblock Cambridge University Press, Cambridge, 1989.
 	
 	\bibitem{SCHECHTMAN}
 	Gideon Schechtman.
 	\newblock A remark concerning the dependence on {$\epsilon$} in {D}voretzky's
 	theorem.
 	\newblock In {\em Geometric aspects of functional analysis (1987--88)}, volume
 	1376 of {\em Lecture Notes in Math.}, pages 274--277. Springer, Berlin, 1989.
 	
 	\bibitem{SCHIKHOF}
 	W.~H. Schikhof.
 	\newblock {\em Ultrametric calculus. {An} introduction to {{\(p\)}}-adic
 		analysis}, volume~4 of {\em Camb. Stud. Adv. Math.}
 	\newblock Cambridge: Cambridge University Press, 2006.
 	
 	\bibitem{SZANKOWSKI}
 	Andrzej Szankowski.
 	\newblock On {D}voretzky's theorem on almost spherical sections of convex
 	bodies.
 	\newblock {\em Israel J. Math.}, 17:325--338, 1974.
 	
 	\bibitem{SZAREK}
 	S.~J. Szarek.
 	\newblock On the best constants in the {K}hinchin inequality.
 	\newblock {\em Studia Math.}, 58(2):197--208, 1976.
 	
 	\bibitem{YAMASAKI}
 	Yasuo Yamasaki.
 	\newblock A simple proof of {Kwapien}'s theorem.
 	\newblock {\em Publ. Res. Inst. Math. Sci.}, 20:1247--1251, 1984.
 	
 \end{thebibliography}

\end{document}